\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newcommand{\Cen}{\binom{2n}{n}}
\newcommand{\SL}{\emph{Seven Lines}}
\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\title[Integral lattices of trinomial K3 surfaces]{Integral lattices and Hilbert modular geometry of trinomial K3 surfaces}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\subjclass[2020]{Primary 14J28, 11F41. Secondary 11F03, 11E12, 14K02}
\keywords{K3 lattices, vanishing cycles, Hilbert modular surfaces, congruence subgroups, Ramanujan--Sato series}
\begin{document}
\begin{abstract}
We determine the integral period lattice of the K3 cover attached to
three trinomial coefficients. The leading logarithm of a real vanishing
sphere fixes the scale and four translations generate a sublattice
of the full discriminant. This gives an exact discriminant formula on
every rational affine period line in the chart, the seven individual
discriminants, and a binary form of discriminant $-72$ after removal
of content at the fibre behind the identity N16. We describe the marked Hilbert
modular domain of the two-equal-factor binomial locus and determine
the uniformizing groups of all seven parameter curves. A parity
criterion separates the two signs of the series base even when
the transcendental determinants coincide.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
A rational period vector detects new divisor classes but need not
determine their integral intersection form. For example, passing
from a K3 surface to a quotient by symplectic involutions can
preserve all Picard numbers and alter the discriminant group.
We treat the covering surface attached to the products of \SL{}
\cite{SL}. We use the rational coordinates of \cite{II}.
We recall the precise period inputs and prove the integral
normalizations here. All lattices refer to complex geometric fibres.

\begin{introtheorem}\label{a3}
For the generic moving cohomology in the coordinates
$(1,t,t_0^2-t_1^2-t_2^2-t_3^2)$, the integral lattice is
\[
 \{(X,T,W)\in\mathbb Z^6:\textstyle\sum_{j=0}^3 T_j
 \equiv0\bmod2\},\qquad
 \|(X,T,W)\|^2=2(T_0^2-T_1^2-T_2^2-T_3^2)-2XW.
\]
This lattice is isometric to
$H\oplus H(2)\oplus\langle-4,-4\rangle$ for the hyperbolic plane $H$.
\end{introtheorem}

The proof combines Theorems~\ref{thm:integral-trinomial}
and~\ref{thm:marking}. The former computes a determinant by integral
descent of sections on an elliptic surface. The latter uses a
vanishing sphere to calibrate the basis. Neither argument assumes an
integral identification with a six-line double plane.

\begin{introtheorem}\label{b3}
On any rational affine period line $t=a+b\tau$ in the chart with
$D(b)>0$, the absolute non-CM determinant is $2d^2D(p)$, where
$p$ is the primitive direction in the even-sum lattice and $d$ is
the order of $a$ modulo this lattice and the rational direction.
On VIII-6, VII-14a, VII-14b, VII-2a, VII-2b, VII-34 and IX-6 it is,
respectively,
\[
 288,\ 56,\ 224,\ 128,\ 288,\ 68,\ 216 .
\]
At the CM point $x=9/7$ of VIII-6 the transcendental lattice is
$\langle8,36\rangle$.
\end{introtheorem}

Theorem~\ref{thm:raysdisc} gives the lattice and the CM kernel,
and Corollary~\ref{cor:discseven} computes the seven rows. The
two-equal-factor binomial surface carries a marked period domain
over $\mathbb Q(\sqrt2)$ with explicit graphs for extra divisor
classes, as in Proposition~\ref{prop:hilbert-seven}.

\begin{introtheorem}\label{c3}
The inverses of the seven rational substitutions $R(x)=X_\ell(\tau)$
are Hauptmoduln for congruence subgroups of the full Atkin--Lehner
extensions. Their indices in the preceding order are $2,2,2,4,6,1,6$.
For the associated dihedral towers of Proposition~\ref{prop:dihedral}
the exact congruence condition is divisibility of the eta exponent
by the root degree.
\end{introtheorem}

Section~\ref{sec:dihedral} treats these groups independently of
the integral marking. They uniformize the rational parameters.
Determining the full monodromy of the higher-dimensional family
is a separate problem.

\section{Proof strategy and dependencies}
\begin{figure}[ht]
\centering
\begin{tikzpicture}
\node[ext] (sl) at (0,0) {Hauptmodul data\\\cite{SL}};
\node[ext] (geom) at (4.9,0) {Rational geometry\\\cite{II}};
\node[ext] (lat) at (9.8,0) {Lattice criteria\\\cite{Nik,Mor}};
\node[base] (dd) at (0,-2) {Dihedral towers\\Prop.~\ref{prop:dihedral}};
\node[base] (per) at (4.9,-2) {Period coordinates\\Prop.~\ref{thm:rankthree}};
\node[base] (ns) at (9.8,-2) {Elliptic surfaces\\Thm.~\ref{thm:integral-trinomial}};
\node[main] (c) at (0,-4) {Uniformizing groups\\Thm.~\ref{c3}, \ref{thm:sevenuniform}};
\node[main] (a) at (4.9,-4) {Integral marking\\Thm.~\ref{a3}, \ref{thm:marking}};
\node[base] (h) at (9.8,-4) {Hilbert domain\\Prop.~\ref{prop:hilbert-seven}};
\node[main] (b) at (4.9,-6) {Exact determinants\\Thm.~\ref{b3}, \ref{thm:raysdisc}};
\foreach \start/\finish in {sl/dd,geom/per,lat/ns,geom/ns,dd/c,ns/h,per/a,ns/a,a/b}
\draw[arr] (\start)--(\finish);
\end{tikzpicture}
\caption{Dashed boxes denote inputs and shaded boxes the main
results. The two central calculations meet in the determinant
comparison of Theorem~\ref{thm:marking}.}
\end{figure}
All specialized lattices use the intersection with a rational
subspace in a marked fibre. This keeps the integral saturation
visible at a CM point. On the modular side we use local ramification
for the signatures and a separate multiplier calculation for the
congruence property.
\section{Geometric model and rational inputs}
We recall the parts of \cite[Sections~4, 5, 7]{II} needed to fix
the normalization. Write $T_n(b,c)=[t^n](t^2+bt+c)^n$ and
\[
 \mathcal F=\sum_{n\ge0}z^n\prod_iT_n(b_i,c_i),\quad
 u_i=c_i/b_i^2,\quad v=z b_1b_2b_3 .
\]
The binomial $T_n(2,1)$ is placed last. In affine coordinates
$r_1,r_2$ put $P_i=r_i^2+b_i r_i+c_i$, $Q_i=r_i$,
$U=Q_1Q_2$, $V=P_1P_2$, $\gamma_\pm=b_3\pm2\sqrt{c_3}$.
All $P_i,Q_i$ are homogenized to degree two.

\begin{proposition}[Geometric model]\label{prop:k3}
Assume $zc_1c_2c_3\ne0$, $b_i^2\ne4c_i$ for $i=1,2$, and
\begin{equation}\label{eq:k3-open}
 z\prod_i (b_i+2\epsilon_i\sqrt{c_i})\ne1\quad(\epsilon_i=\pm1).
\end{equation}
The smooth minimal model $S$ of
\begin{equation}\label{eq:k3-double}
 w^2=(U-z\gamma_+V)(U-z\gamma_-V)
\end{equation}
is a K3 surface with form $\omega=dr_1\wedge dr_2/w$. Its elliptic
fibration is a quadratic base change of the pencil $U/V$.
\end{proposition}
\begin{proof}
The pencil on $\mathbb P^1\times\mathbb P^1$ has eight simple base
points where a root of $P_i$ meets a root of $Q_j$ for $i\ne j$.
Their blowups produce a rational elliptic surface $R_0$ with eight
sections, by adjunction. Away from the grids the critical points
satisfy $r_i^2=c_i$ by differentiating
$V/U=\prod_{i=1}^2(r_i+b_i+c_i/r_i)$. Thus the two branch fibres
are smooth and disjoint except that a zero $\gamma_\pm$ contributes
the grid $U=0$ with four nodes. Blow up these additional nodes when
present. The branch divisor on the resulting rational surface is
smooth and linearly equivalent to twice its anticanonical divisor,
by bidegree and the multiplicity two at each blowup. The double
cover formula gives trivial canonical bundle and vanishing
irregularity. At a node, in a blowup chart $(s,st)$ the numerator
and denominator of the form both acquire the same factor $s$.
Dividing the equation by $V^2$ gives the base change. Finally the
torus $z\prod_{i=1}^3(r_i+b_i+c_i/r_i)=1$ gives this quadratic
extension on solving for $r_3$. Thus changing the eliminated factor
gives isomorphic smooth K3 models whenever both descriptions apply.
\end{proof}

\begin{proposition}[Dimension input]\label{prop:six-lines}
The very general ranks on the ambient space, type VIII ($u_1=u_2$),
type IX ($u_3=1/4$) and type VII (both) are $16,17,17,18$,
respectively. The ambient surface maps with degree four to a
six-line double plane.
\end{proposition}
\begin{proof}
For the quotient put $\xi=r_1+b_1+c_1/r_1$ and
$\eta=(r_2+b_2+c_2/r_2)^{-1}$. Then
$W=-(r_1-c_1/r_1)(r_2-c_2/r_2)\eta^2w/U$ satisfies
\[
 W^2=((\xi-b_1)^2-4c_1)((1-b_2\eta)^2-4c_2\eta^2)
       (\eta-z\gamma_+\xi)(\eta-z\gamma_-\xi).
\]
There are two choices for each $r_i$ and $w$ is then determined.
The map identifies the rational transcendental spaces by pullback
and the projection formula, since their holomorphic lines agree.
For the ranks one can use \cite[Proposition~4.2]{II}. Alternatively
the period vector below varies with respectively $4,3,3,2$
independent coordinates, with a constant coordinate zero for a
binomial and two coordinates equal for equal factors. Its smallest
generic rational span thus has dimensions $6,5,5,4$ by the
nondegenerate quadratic term. Taking orthogonal complements in
the K3 lattice gives the asserted ranks.
\end{proof}

\begin{proposition}[Rational period input]\label{thm:rankthree}
With normalization $(2\pi i)^{-2}\omega$, the coordinates on the
orthogonal complement of persistent divisors are
\[
 f(1,t_0,t_1,t_2,t_3,D(t)),\quad f=\mathcal F,\quad
 t_0=2t_v+\sum_{i=1}^3t_i,\qquad D(t)=t_0^2-\sum_{i=1}^3t_i^2.
\]
The functions $q_j=\exp(2\pi i t_j)$ for $j=1,2,3,v$ are local
coordinates near the full cusp with $q_i/u_i,q_v/v$ holomorphic
units of constant term one. For $w_i=\sqrt{1-4u_i}$ positive on
$0<u_i<1/4$, the boundary values are
\[
 q_i|_{v=0}=(1-w_i)/(1+w_i),\qquad
 (q_v/v)|_{v=0}=\prod_i((1+w_i)/2).
\]
The moving space on each individual modular line has rank three,
with projective period $(1,\tau,\tau^2)$ in rational coordinates.
\end{proposition}

We invoke \cite[Lemma~7.2 and Theorems~5.1, 7.4--7.6]{II}
for this input. More explicitly the $q_i$ are real positive for the
small positive real arguments used below. At an excess over $1/4$
the branch is $w_i=+i\sqrt{4u_i-1}$. Equal factors give equal
coordinates by symmetry. The boundary Jacobian in the $w_i,v$
coordinates is triangular with nonzero diagonal, so the same
coordinates are independent at small nonzero $v$ in those charts.
For a binomial $t_3=0$ one uses the simultaneous resolution after
the square-root base change. Locally the four extra grid nodes
have equation $st=y^2-r^2$, with $r$ a parameter proportional to
$w_3$ up to a unit. Blowing up $(s,y-r)$ gives charts
$y=r+sk,\ t=k(2r+sk)$ and $y=lt-r,\ s=l(lt-2r)$.
The smooth local family transports the entire integral marking
to that stratum. The rank-three assertion applies on the regular
open of each modular line, excluding singular fibres and the
ramification and exceptional values of the modular parameters.
The next section fixes the seven substitutions.
\section{The seven lines and their modular coordinates}\label{sec:setup}
The rational data and modular functions below are from \cite{SL}. We normalize all series at the cusp $x=0$ and keep the original order of rows. Write $T_n(b,c)=[t^n](t^2+bt+c)^n$.

Write $C_n=\Cen$ and $T(b,c)=T_n(b,c)$ in tables. Set $F=\sum a_n$, $J=\sum n a_n$, and $\theta=x\,d/dx$. The following parameterizations fix all normalizations. Here $B=(3-x)(9+x)$.
\begin{center}
\small\renewcommand{\arraystretch}{1.48}
\begin{tabular}{@{}lll@{}}\toprule
Line & $a_n$ & $R(x)$ \\ \midrule
VIII-6 & $T(1-x,1)T(B,9B)^2[x/(B(x+3)^4)]^n$ & $x^2/((x+9)(5x+9))$\\
VII-14a & $C_n T(1+x^2,x^2)^2[x/((1+x)^3(1-3x+4x^2))]^n$ & $-x(1+x)/(1-7x)$\\
VII-14b & $C_nT(1,u)^2z^n$ & $x^2$\\
VII-2a & $C_nT(2-x,2)^2[x/(4(1+x)(2+x)^2)]^n$ & $x^4/(4096(1+x)^2)$\\
VII-2b & $C_nT(1,u)^2z^n$ & $x^6/(1-12x^2)^2$\\
VII-34 & $C_nT(1,u)^2z^n$ & $x/(x+2)$\\
IX-6 & $C_nT(b_1,1)T(b_2,1)/(b_1+b_2)^{2n}$ & $x^3/(1+8x^3)^2$\\ \bottomrule
\end{tabular}
\end{center}
The three normalized pairs $(u,z)$ in order are
\begin{align*}
 &\left(\frac{x^2(2x-1)^2}{(x-1)^2(7x^2-2x-1)},
 \frac{-x(x-1)^2(7x^2-2x-1)}{(2x+1)(5x^2-1)^2}\right),\\
 &\left(\frac{(1-3x)^4}{3(1-4x)(1-6x)^2},
 \frac{3x(1-4x)(1-6x)^2}{(1+3x)^2(1-12x^2)}\right),\\
 &\left(\frac{4x(x+2)}{(x^2+2x+4)^2},\frac{x^2(x^2+2x+4)^2}{4(x-2)^2(x^2-2)^2}\right).
\end{align*}
With $P=x^2-x+1$, use
\[
 b_1=\frac{2x^5+12x^4-2x^3+5x^2+1}{xP^2},\qquad
 b_2=-\frac{2x^4-4x^3-6x^2+8x-1}{P^2}.
\]
At the cusp use $(xb_1,x^2)$ and base $1/(x(b_1+b_2)^2)$ in IX-6, by homogeneity. This bounded presentation is used for the period argument.

\subsection{Modular coordinates}
For $\eta_j=\eta(j\tau)$ use
\[
\begin{array}{ll}
 X_2=w/(1+64w)^2,& w=(\eta_2/\eta_1)^{24},\\
 X_6=1/(a+81/a+14),& a=(\eta_1\eta_2/(\eta_3\eta_6))^4,\\
 X_{14}=h/((1+h)(1+8h)),& h=(\eta_2\eta_{14}/(\eta_1\eta_7))^3,\\
 X_{34}=(f+17/f+2)/(k+16/k+5(f+17/f)+18),&
 f=\eta_1\eta_2/(\eta_{17}\eta_{34}),\\
 & k=(\eta_1\eta_{17}/(\eta_2\eta_{34}))^4 .
\end{array}
\]
The four polynomials $G_\ell(T)$ are
\begin{align*}
 G_2&=1-256T,& G_6&=(1+4T)(1-32T),\\
 G_{14}&=(1-4T)(1-18T+49T^2),&
 G_{34}&=(1-T)(1-T-4T^2)(1-9T+16T^2).
\end{align*}

On the seven curves put $Q=\exp(2\pi i\tau)$ with $X_\ell(\tau)=R(x)$
as in \cite[Theorem~7.4]{II}, and set $\zeta=e^{\pi i/3}$.
Take positive real roots of $Q$ near positive $x=0$ whenever fractional
powers occur. We record the identities of germs from \cite{II}.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lllll@{}}
\toprule
Curve & $q_1$ & $q_2$ & $q_3$ & $q_v$\\
\midrule
VIII-6 & $\zeta^{-2}$ & $\zeta^{-1}$ & $\zeta^{-1}$ & $\zeta^2Q^{1/2}$\\
VII-14a & $Q^2$ & $Q^2$ & $1$ & $-Q$\\
VII-14b & $-Q$ & $-Q$ & $1$ & $Q^{1/2}$\\
VII-2a & $-i$ & $-i$ & $1$ & $i Q^{1/4}$\\
VII-2b & $\zeta^{-1}$ & $\zeta^{-1}$ & $1$ & $\zeta Q^{1/6}$\\
VII-34 & $Q$ & $Q$ & $1$ & $Q^2$\\
IX-6 & $Q^{2/3}$ & $\zeta^{-2}$ & $1$ & $\zeta Q^{1/3}$\\
\bottomrule
\end{tabular}
\end{center}
Use the order of factors of Section~\ref{sec:setup}, with the binomial
last and the single factor first for VIII-6.
\section{Integral lattices, real multiplication and the seven curves}
\label{sec:lattices}

We use $S$ for the original K3 surface of \eqref{eq:k3-double},
$T(S)=\operatorname{NS}(S)^\perp\subset H^2(S,\mathbb Z)$,
and $H$ for the integral hyperbolic plane. We write $L(k)$ for a lattice
with its pairing multiplied by $k$, and $A_L=L^\vee/L$ with the
discriminant form $q_L$ valued in $\mathbb Q/2\mathbb Z$ for even $L$.
All geometric statements here are over $\mathbb C$.

\begin{theorem}\label{thm:integral-trinomial}
For a very general point of each of the four spaces in
Proposition~\ref{prop:six-lines}, the transcendental lattice, the
nontrivial invariant factors of $A_{T(S)}$, and the existence of a
Shioda--Inose structure are as follows.
\[
\begin{array}{c|l|c|c}
 & T(S) & \text{invariant factors} &\text{Shioda--Inose}\\ \hline
\text{ambient}& H\oplus H(2)\oplus\langle-4,-4\rangle&2,2,4,4&\text{no}\\
\mathrm{VIII}& H\oplus H(4)\oplus\langle-4\rangle&4,4,4&\text{no}\\
\mathrm{IX}& H\oplus H(2)\oplus\langle-8\rangle&2,2,8&\text{no}\\
\mathrm{VII}& H\oplus\langle-4,8\rangle&4,8&\text{yes}
\end{array}
\]
All regular fibres of type VII, and all regular fibres on the seven
individual lines of Proposition~\ref{thm:rankthree}, admit a
Shioda--Inose structure.
\end{theorem}

\begin{proof}
Let $e$ record equality of the first two normalized factors and $f$
the binomial condition on the third, with values zero or one.
Choose equal representatives in case $e=1$. On the rational elliptic
surface $R_0$ obtained from the pencil $U/V$, the grids $U=0,V=0$
are both $I_4$. Away from the grids, a singularity must be one of the
four critical points described in Proposition~\ref{prop:k3}. Each is
an ordinary node by the diagonal nondegenerate Hessian. Generically
the critical values are distinct except for the pair that gives the
factored $I_2$ member when $e=1$. A member with just one node is
irreducible since complementary nonzero bidegrees adding to $(2,2)$
have intersection at least two. Thus the additional fibres are
$4-2e$ of type $I_1$ and $e$ of type $I_2$.

The quadratic base change doubles each of the reducible fibres except
that $f=1$ replaces the two copies over $U=0$ by an $I_8$. Indeed,
ramification inserts one exceptional curve at each of the four
nodes in the local model $xy=t^2$. There is always a smooth branch
fibre. The ranks of the root lattices on $R_0$ and $S$ are respectively
$6+e$ and $12+2e+f$. By Shioda--Tate and
Proposition~\ref{prop:six-lines}, the Mordell--Weil ranks are both
$2-e$. We use here the usual description of the section group as
the quotient of the N\'eron--Severi group by the zero section and
vertical classes, obtained by restriction to the generic fibre
and subtraction of the degree times the origin. See \cite[Theorem~6.3]{SS}.

\emph{Integral descent.} Take one of the exceptional sections as origin.
If $P$ is any section after base change and $\sigma$ the deck
transformation, then $\sigma P-P$ is torsion because the old group
has full rank. It specializes to zero at the ramified smooth fibre,
where $\sigma$ acts trivially. Specialization on torsion at good
reduction in residue characteristic zero is injective, as the
$n$-torsion is finite \'etale there for every $n$. Thus $\sigma P=P$
and $P$ descends. The eight exceptional sections together with the
vertical divisors generate $\operatorname{NS}(R_0)$, since adding
exceptional divisors to grid components recovers the two rulings.
It follows that the fibre, the eight lifted sections and the components
of the reducible fibres generate $\operatorname{NS}(S)$ integrally.

\emph{The integral calculation.} Write $P_i=(r_i+d_i)(r_i+d_i')$ with
consistent labels in the equal case. Number the two grids cyclically
from $0$ to $3$ in the orders
\[
 (r_1=0,r_2=0,r_1=\infty,r_2=\infty),\qquad
 (r_1=-d_1,r_2=-d_2,r_1=-d_1',r_2=-d_2').
\]
The sections are indexed by $(i,j)$ of opposite parity, their two
incidences. Use the fibre of square zero, with intersection one
with each section, and the eight disjoint sections of square $-2$.
For each $I_m$ omit component zero and take minus the Cartan matrix
of $A_{m-1}$ on the rest. The incidences are $i$ on the first grid
($2i$ when ramified), $j$ on the second. For each extra $I_2$ retain
the component $r_1r_2+d_1(r_1+r_2)+c_1=0$. Substitution gives
intersection one precisely when
$\lfloor i/2\rfloor\ne\lfloor j/2\rfloor$. All unlisted pairings vanish.

Here are reproducible finite calculation details. On this Gram
matrix take the columns of the right unimodular Smith multiplier
corresponding to nonzero entries and restrict the pairing to them.
This divides by the integral radical, exactly the relations by
nondegeneracy of $\operatorname{NS}$. For the resulting matrix $B$,
if $D=P B Q$ is Smith form, use $P^{-t}B^{-1}P^{-1}$ on the
coordinates with $|D_{ii}|>1$ to compute $q_{\rm NS}$. This gives
the invariant factors in the table. To check the sign of the form,
delete the initial $H$ from each proposed $T$ and call its remaining
matrix $C$. The dual basis classes of $C$ have the indicated orders
in that order. Enumerate their images in $\prod_i\mathbb Z/|D_{ii}|$
respecting these orders. Impose norms $-(C^{-1})_{ii}$ modulo $2$,
pairings $-(C^{-1})_{ij}$ modulo $1$ for $i<j$, and odd determinant
of the image matrix. The last condition gives surjectivity modulo two
and hence on these finite two-groups. Each search succeeds in a group
of order at most $64$. The exact implementation in
\texttt{lattice\_certificate.py} checks all these equalities.

The K3 lattice is unimodular, so the required form is $-q_{\rm NS}$.
The signatures agree and in each case the indefinite lattice has
rank at least two more than the length of its discriminant group.
Thus the table follows from \cite[Proposition~1.6.1 and Corollary~1.13.3]{Nik}.

By \cite[Theorem~6.3]{Mor}, the criterion is a
primitive embedding $T(S)\hookrightarrow H^3$ (orthogonal sum).
In rank six the lattice would be unimodular. In rank five the
discriminant group would be cyclic by the rank of the complement.
For type VII use the first $H$ and the primitive vectors
$e_2-2f_2,e_3+4f_3$ in the remaining hyperbolic pairs. Under
specialization in a smooth family, the transcendental lattice
embeds primitively into the very general one in a local marking,
by persistence of the generic divisors. Finally, every even
lattice of rank at most three embeds primitively in $H^3$. Write
its Gram matrix as $C+C^t$ with $C$ integral and take the vectors
$e_i+\sum_j C_{ij}f_j$. This applies to all seven lines.
\end{proof}

\paragraph{Comparison with the six-line models.}
In \cite[Proposition~3.2 and Remark~4.8]{CMS}, the very general double plane $Y$
has $T(Y)=H(2)^2\oplus\langle-2,-2\rangle$ and its partner $X$
has $T(X)=H^2\oplus\langle-2,-2\rangle$. Our ambient $S$ differs
integrally from both. In particular $T(Y)$ and $T(S)$ have the same
determinant but discriminant groups of different exponents.
The degree-four map of Proposition~\ref{prop:six-lines} gives
$T(Y)(4)\hookrightarrow T(S)$ of index $64$, by the degree formula
and the two determinants. Dividing the rational pullback by two
gives a rational Hodge isometry. The integral discrepancy matters
for a Shioda--Inose assertion.

\subsection{The Hilbert period domain of type VII}

\begin{proposition}\label{prop:hilbert-seven}
Write $K=\mathbb Q(\sqrt2)$, let a prime denote its conjugation and
let $N$ denote its norm. In a marking of the persistent transcendental
space $L=H\oplus\langle-4,8\rangle$, the type VII domain is locally
a product of two upper half-planes. The loci of extra divisor classes
are graphs
\begin{equation}\label{eq:hilbert-graphs}
 \tau_2=\frac{2\lambda'\tau_1-n}{2\lambda-2m\tau_1},
 \qquad h=(m,n,r,t)\in L\ \text{primitive},\quad
 \lambda=r+\sqrt2t,\quad h^2=2mn-4N(\lambda)<0 .
\end{equation}
On a varying such graph the very general transcendental lattice is
$h^\perp\subset L$ and
\[
 |\det h^\perp|=\frac{32(-h^2)}{\gcd(m,n,4r,8t)^2}.
\]
Its rational quadratic space contains an isotropic line precisely when
$-h^2/4\in N(K^\times)$. All five type VII modular lines satisfy this
norm condition. In particular, primes $p\equiv3,5\pmod8$ occur in
their very general discriminants to even powers.
\end{proposition}

\begin{proof}
Write the norm on $L$ as $2ab-4N(c+\sqrt2d)$ in coordinates
$(a,b,c,d)$. For an isotropic period with positive real plane,
$a\ne0$, since a positive two-plane cannot be orthogonal to a
nonzero isotropic vector in signature $(2,2)$. Normalize $a=1$,
set $\tau_1=c+\sqrt2d$, $\tau_2=-c+\sqrt2d$. Then $b=-2\tau_1\tau_2$
and the pairing with the complex conjugate is
$8\operatorname{Im}\tau_1\operatorname{Im}\tau_2$.
Choose the upper component. Orthogonality to $h$ gives
\eqref{eq:hilbert-graphs}, whose fractional transformation has
determinant $-h^2$. Two independent additional classes leave at most
isolated periods, so the rank on a varying graph is generically three.
Conversely any varying curve of Picard number at least $19$ lies
locally on one such graph, by countability and analytic continuation.
The homomorphism $x\mapsto(x,h)$ gives
$[L:\mathbb Zh\oplus h^\perp]=|h^2|/\gcd(m,n,4r,8t)$, proving
the determinant formula.

If $h^\perp$ contains a rational isotropic vector, Witt extension
moves that vector to the first isotropic coordinate vector of $H$.
The transformed $h$ therefore has norm $-4N(\lambda_0)$ for some
$\lambda_0\in K^\times$. Conversely if this equality holds, the
vector in the binary summand of that norm is isometric to $h$
over $\mathbb Q$, again by Witt extension. On each type VII line
Proposition~\ref{thm:rankthree} supplies a rational parametrization of
the period conic, hence an isotropic vector. The valuation statement
follows since the indicated primes are inert in $K$.
\end{proof}

This describes marked periods. Identifying the global monodromy
subgroup and computing the parameter functions of the graphs are
separate uniformization problems.

\begin{proposition}\label{prop:abelian-seven}
For type VII the marked periods have an abelian surface model $A$
with an integral Hodge isometry $T(S)\simeq T(A)$, a polarization of
type $(1,2)$ and self-adjoint real multiplication by
$\mathbb Z[2\sqrt2]$. On each of the seven regular modular lines
one can choose a model with $A$ isogenous to
$(\mathbb C/(\mathbb Z+\tau\mathbb Z))^2$, including at CM.
\end{proposition}

\begin{proof}
Identify $H^3$ with $\bigwedge^2\mathbb Z^4$ by using oriented
covectors $a,b,c,d$ and hyperbolic pairs $(ad,bc),(ab,cd),(ac,db)$,
where juxtaposition is wedge product. Under a primitive embedding
of the persistent lattice the period $\Omega$ has $\Omega^2=0$ and
$\Omega\bar\Omega>0$. Thus it is a decomposable two-form whose plane
is complementary to its conjugate. This plane defines $H^{1,0}$ of
a complex torus with the specified integral first cohomology. Its
transcendental lattice equals $T(S)$, since the smallest rational
subspace containing the period is the same and both integral
intersections are primitive.

In type VII take the embedding used in Theorem~\ref{thm:integral-trinomial}.
The orthogonal classes $P=ab+2cd$, $Q=ac-4db$ are of type $(1,1)$.
Since $P^2=4$ and $P$ is primitive, one of $\pm P$ is a polarization
of type $(1,2)$ by the Riemann bilinear relations. In alternating
matrix notation $E=P^{-1}Q$ is a rational complex-linear endomorphism
self-adjoint for $P$, because both forms are invariant under the
complex structure. Multiplication gives $E^2=2I$ and $2E$ is
integral. This embeds the asserted order of discriminant $32$.
We do not claim that this is the entire endomorphism ring.

For each line embed its persistent rank-three lattice primitively,
using the type VII embedding when available. In this fixed space
the period is proportional to
$F_0+\tau F_1+\tau^2 F_2$ with independent rational two-forms by
Proposition~\ref{thm:rankthree}. The square vanishes identically as a
polynomial. In particular $F_0$ and $F_2$ are decomposable and
$F_0F_2\ne0$ by nondegeneracy. Write $F_0=uv$ with $u,v$ rational.
Since $F_1F_0=F_1F_2=0$, there are unique $w,z$ in the plane of
$F_2$ with $F_1=wv+uz$. The relation $F_1^2+2F_0F_2=0$ implies
$wz=F_2$. The period therefore factors as
$(u+\tau w)(v+\tau z)$ in a rational basis, proving the isogeny
and projectivity. This argument gives Hodge models, without
specifying equations for the quotient involutions.
\end{proof}

\section{A torus and a vanishing sphere}\label{sec:integral}
A discriminant form does not identify the integral vectors giving an
actual period. We use a real cycle with two independent normalizations.
Its intersection with the torus is local, while its leading logarithm
measures the area of a large real domain.

Write $[t,t']=t_0t'_0-\sum_{i=1}^3t_it'_i$, $D(t)=[t,t]$. Use the
rational cohomology coordinates $(X,T,W)$ in which the normalized
period vector is
\[
 f n(t)=f(1,t,D(t)),\qquad f=\mathcal F .
\]
These are evaluations on the rational cycles giving the six indicated
periods, restricted to the orthogonal complement of generic divisors.
The first coordinate is evaluation on the torus. Coordinate vectors
are $e_X,e_0,e_1,e_2,e_3,e_W$. Identify homology and cohomology by
Poincar\'e duality.

\begin{theorem}\label{thm:marking}
With real branches at $0<u_i<1/4$ and small positive $v$, the pairing
and integral lattice of the moving space are
\begin{align}
 B((X,T,W),(X',T',W'))&=2[T,T']-XW'-X'W,\label{eq:pair}\\
 \Lambda&=\mathbb Ze_X\oplus P\oplus\mathbb Ze_W,\qquad
 P=\{T\in\mathbb Z^4:\ \textstyle\sum_{j=0}^3T_j\equiv0\bmod 2\}.
 \label{eq:integral}
\end{align}
The statement continues by transport along the chosen branches.
\end{theorem}

\begin{proof}
The projective image contains an open set of the irreducible
quadric $XW=D(T)$ by the local inverse in \cite[Theorem~7.6]{II}.
Thus the intersection form is $cB$ for a rational constant $c$.
Positivity on the period plane gives $c>0$ since
$B(n,\bar n)=4D(\operatorname{Im}t)>0$ near the real cusp.

\emph{Two cycles.}
Set $b_i=1$, $c_i=u_i$, $z=v$ and $\gamma_\pm=1\pm2\sqrt{u_3}$.
Use $r_1,r_2$ on the base quadric and put
$a_i=2\sqrt{u_i}$, $A_i=1+r_i+u_i/r_i$ for $i=1,2$. The normalized
two-form is
\[
 \frac{1}{(2\pi i)^2}
 \frac{dr_1}{r_1}\wedge\frac{dr_2}{r_2}
 \big/\sqrt{(1-v\gamma_+A_1A_2)(1-v\gamma_-A_1A_2)}.
\]
Take the torus $\Gamma$ on the sheet near $+1$ over
$|r_i|=\sqrt{u_i}$. Its period is $f$ by the constant term calculation.
For
\[
 0<v<v_*=\frac1{(1+a_1)(1+a_2)\gamma_+}
\]
also take the double of the real closed disc
\[
 r_i=\sqrt{u_i}e^{s_i},\quad s_i\in\mathbb R,\qquad
 v\gamma_+(1+a_1\cosh s_1)(1+a_2\cosh s_2)\le1 .
\]
The logarithm on the left is strictly convex and proper with minimum
at $s=0$. The two sheets meet on the boundary, where the other factor
is nonzero. The result is a smooth sphere $\delta$ shrinking to the
ordinary double point at $v_*$. Its self-intersection is $-2$.
Indeed it is a real component of a smooth complex surface, and
multiplication by $i$ identifies the tangent and normal bundles with
reversed orientation in complex dimension two. The two cycles meet
only over $(\sqrt{u_1},\sqrt{u_2})$, in one sheet and transversally
by the real and imaginary logarithmic directions.
Thus $|\Gamma\cdot\delta|=1$.

For distinct generic $u_i$ the grid components and sections span
the generic divisor space by Theorem~\ref{thm:integral-trinomial}.
Both compact cycles miss these divisors. In fact the roots of
$r_i^2+r_i+u_i$ are negative with absolute values strictly on either
side of $\sqrt{u_i}$. The fibre class is a sum of grid classes.
Thus $\Gamma,\delta$ belong to the integral moving lattice. They
vary continuously over a small open real chamber.

\emph{Asymptotic period.}
Orient $\delta$ so its period is twice the integral over the disc
with positive square root and measure $ds_1\,ds_2$, including
the common factor $(2\pi i)^{-2}$. Write
\[
 R=\log(v_*/v),\qquad x_j=\log\frac{1+a_j\cosh s_j}{1+a_j},
 \qquad k=\gamma_-/\gamma_+\in(0,1).
\]
On the first quadrant the Jacobian factors are
$ds_j/dx_j=1+g_j(x_j)$ with
$g_j=O(x_j^{-1/2})$ at zero and $O(e^{-x_j})$ at infinity.
The integrand factor is
\[
 ((1-e^{-x_3})(1-ke^{-x_3}))^{-1/2}=1+g_3(x_3),
 \qquad x_3=R-x_1-x_2
\]
with the same bounds. The integral on $x_1+x_2\le R$, $x_i\ge0$,
of the product of the three factors is $R^2/2+O(R+1)$.
A single $g_j$ costs at most $R\|g_j\|_1$ and two cost at most
the product of their $L^1$ norms. For three, some $x_j$ is at least
$R/3$, so use its exponential bound and integrate the other two.
Counting four quadrants and both sheets gives
\begin{equation}\label{eq:discint}
 (2\pi i)^{-2}\int_\delta\omega
 =\frac{4\log^2 v+O(|\log v|+1)}{(2\pi i)^2}
 \qquad (v\to0^+).
\end{equation}
\emph{Absolute normalization.}
Here $f$ is real, $t$ purely imaginary and $D(t)$ real. In the
rational linear combination of these six periods representing
$\delta$, all coefficients of $ft_j$ vanish. Indeed the imaginary
part vanishes throughout the open real chamber and the four coordinates
are independent by the local inverse. Since
$t_0=2\log v/(2\pi i)+O(1)$, the other $t_j$ being bounded,
\eqref{eq:discint} identifies its period as $f(D(t)+h)$ for a
rational $h$. In coordinates this gives
\[
 \Gamma=-e_W/c,\qquad \delta=-(e_X+he_W)/c .
\]
Their intersection has absolute value $1/c$, whence $c=1$, and
$\delta^2=-2h=-2$ gives $h=1$. Both $e_X$ and $e_W$ are integral.

\emph{Saturation.}
The four cusp loops around $v=0,u_i=0$ translate $t$ by $2e_0$
and $e_0+e_i$ respectively. This follows from the logarithmic
expansions with single-valued regular parts. Their actions or
inverses in the moving space are
\[
 (X,T,W)\longmapsto (X,T+Xa,W+2[a,T]+XD(a)).
\]
Indeed these maps act as indicated on $f n(t)$ and the period
vectors span. Each preserves the integral lattice by monodromy.
Applying the maps to $e_X$ proves integrality of the four translation
vectors, since $e_W$ is integral. They generate $P$. The resulting
sublattice has absolute determinant $2^4[\mathbb Z^4:P]^2=64$.
This is the determinant of the entire moving lattice by
Theorem~\ref{thm:integral-trinomial}, proving equality.
\end{proof}

This computation concerns the covering surface $S$. Its degree-four
map to a six-line double plane gives an isometry on the rational
transcendental spaces after scaling. It need not preserve the integral
coordinates. In particular we do not assert the integral basis
conjecture for that double plane in \cite[Conjecture~4.9]{HLY}.

\paragraph{Checks on the marking.}
A binomial in the last slot imposes $T_3=0$. Equality of the first two
factors imposes $T_1=T_2$. The periods fill open subsets of the
resulting sections by the local inverse, and the lattice is intersected
integrally because it is primitive. For type VII this gives $T_0=2d$,
$T_1=T_2=c$, thus $2D(T)=8d^2-4c^2$. For type VIII the two remaining
coordinates $T_0,T_3$ have equal parity, giving $H(4)$ on the basis
$(1,\pm1)$. For type IX the coordinates $(T_0,T_1,T_2)$ have even
sum. The vectors $(1,1,0),(1,0,1),(2,2,2)$ have coordinate
determinant of absolute value two and Gram matrix
$H(2)\oplus\langle-8\rangle$. This recovers all three
specializations of the independent elliptic surface calculation.

\section{Integral discriminants on rational rays}
Let $t=a+b\tau$ with $a,b\in\mathbb Q^4$ and $D(b)>0$ describe a
curve in the marked chart. We use the term ray for such a curve
near the boundary, as in \cite[Theorem~7.6]{II}. Select the positive
multiple $p$ of $b$ generating $P\cap\mathbb Q b$. Let $d$ be the
least positive integer such that
\[
 (da+\mathbb Q b)\cap P\ne\varnothing,\qquad
 t_*\in(da+\mathbb Q b)\cap P .
\]
\begin{theorem}\label{thm:raysdisc}
At every regular non-CM point, in the order
$E=-e_W,\ B_0=(0,p,0),\ A=(d,t_*,0)$, the transcendental lattice
has Gram matrix and absolute determinant
\begin{equation}\label{eq:discray}
 \begin{pmatrix}
 0&0&d\\
 0&2D(p)&2[p,t_*]\\
 d&2[p,t_*]&2D(t_*)
 \end{pmatrix},
 \qquad |\det T|=2d^2D(p).
\end{equation}
At a CM point with primitive equation $L\tau^2+M\tau+N=0$,
form the functional $\ell$ on the three coefficient vectors of
$n(a+b\tau)$ in ascending powers of $\tau$ by assigning them
$N,M,L$ respectively. The integral lattice is the kernel of
$\ell$ in the displayed basis.
\end{theorem}

\begin{proof}
The smallest rational space containing a period is the
transcendental space by orthogonality and the Lefschetz theorem
on $(1,1)$ classes. At a non-CM point $1,\tau,\tau^2$ are independent
over $\mathbb Q$. The three coefficient vectors therefore span that
space. The quadratic coefficient is $D(b)e_W$, so the space is
defined by the single vector condition $T-Xa\in\mathbb Q b$, with
$W$ free. The possible integral $X$ form the subgroup $d\mathbb Z$
by definition. Subtract a multiple of $A$ and then of $B_0$, leaving
a multiple of $E$. This proves the basis and the determinant follows
by expansion. At CM there is exactly one additional rational relation
on the three coefficients, giving the stated kernel. Primitivity
of the ambient moving lattice makes both intersections saturated,
also across a single binomial specialization by simultaneous
resolution.
\end{proof}
\begin{corollary}\label{cor:discseven}
For the seven curves the integral data are as follows, writing
vectors in the order $0,1,2,3$. Entries in the last column apply
to regular non-CM points.
\begin{center}\small
\begin{tabular}{@{}llllrr@{}}
\toprule
Line & $a$ & $p$ & $t_*$ & $d$ & $|\det T|$\\
\midrule
VIII-6 & $(0,-2,-1,-1)/6$ & $(2,0,0,0)$ & $(0,-2,-1,-1)$ &6 &288\\
VII-14a & $(1,0,0,0)$ & $(6,2,2,0)$ & $(4,1,1,0)$ &1 &56\\
VII-14b & $(2,1,1,0)/2$ & $(6,2,2,0)$ & $(2,1,1,0)$ &2 &224\\
VII-2a & $(0,-1,-1,0)/4$ & $(2,0,0,0)$ & $(0,-1,-1,0)$ &4 &128\\
VII-2b & $(0,-1,-1,0)/6$ & $(2,0,0,0)$ & $(0,-1,-1,0)$ &6 &288\\
VII-34 & $(0,0,0,0)$ & $(6,1,1,0)$ & $(0,0,0,0)$ &1 &68\\
IX-6 & $(0,0,-1,0)/3$ & $(4,2,0,0)$ & $(2,1,-1,0)$ &3 &216\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
Insert the rows of \cite[Theorem~7.4]{II}, taking $t_0=2t_v+
\sum_i t_i$. Changing a logarithm by an integer translates
$t$ by a member of $P$ and gives an integral isometry as in
Theorem~\ref{thm:marking}. On the two level-fourteen lines the
primitive ordinary direction is $(3,1,1,0)$, of odd coordinate
sum. Its double generates the intersection with $P$. The first
line of this pair admits $t_*=a+(3,1,1,0)$. On the second,
integrality of the coordinate at index one would force the
multiplier of $(3,1,1,0)$ to be a half-integer for $d=1$, making
coordinate zero nonintegral. On IX-6 the primitive ordinary direction
$(2,1,0,0)$ again has odd sum. Coordinate two forces $3\mid d$.
For the remaining constant phases the nonzero denominators away
from coordinate zero force $d$ directly. All proposed $t_*$ have
even sum, and \eqref{eq:discray} completes the calculation.
\end{proof}

\paragraph{The fibre behind N16.}
Men\dj{}u\v{s}i\'c's identity N16 uses the series with terms proportional to
$T_n(2,49)T_n(24,294)^2/(-60000)^n$ on VIII-6 at $x=9/7$,
as in \cite[Remark~8.4]{SL}. Here $R=1/96$ corresponds to
$\tau=i/\sqrt2$ by \cite[Table~14]{CCY}. This lift is reached
from the cusp on the imaginary axis. Indeed there is no elliptic
value in $0<X_6\le1/96$ by Section~\ref{sec:dihedral}, and
$X_6$ is real on this axis with positive leading coefficient.
For clarity, the Fricke fixed point at $i/\sqrt6$ maps to $1/32$
by the eta transformation and lies below $i/\sqrt2$. The only
possible finite positive elliptic value between these two heights
or above them is $1/32$, which forces $a=9$ in the notation of
Section~\ref{sec:setup}. On $\tau=iy$, $a=(\eta_1\eta_2/
(\eta_3\eta_6))^4$ is strictly increasing in $y$ by the product
$\eta_j/\eta_{3j}=q^{-j/12}\prod_{n\ge1}
(1+q^{jn}+q^{2jn})^{-1}$. Thus there is no such obstruction.
The rational function $R$ increases to $1/96$ on the real segment.
Take small detours around the finitely many excluded parameters.
The lift continues across their images since $X_6$ is regular
there. In particular a change of the cycle selected by a real
series after $x=3/5$ does not alter the transported period line.

The fibre is regular at $9/7$. For example the largest absolute
critical product is $16(24+2\sqrt{294})^2/60000<1$. In the basis of
Theorem~\ref{thm:raysdisc} the period is
\[
 n=A/6+(\tau/2)B_0+(1/6-\tau^2)E.
\]
Consequently $A+4E,B_0$ generate its integral transcendental
lattice, of Gram matrix $\operatorname{diag}(36,8)$. Dividing the
associated binary quadratic form by its content gives $2x^2+9y^2$
after interchanging variables. Its discriminant $-72=9(-8)$ is
that of the order of conductor three in $\mathbb Q(\sqrt{-2})$.
This statement concerns the quadratic form. It makes no assertion
about the field of definition of a particular correspondence.

\subsection{From the discriminant of the lift to the determinant of the surface}
The kernel description can be made uniform over every order on a ray. This matters when comparing discriminant tables. The order in the modular parameter and the primitive form of the surface may have different conductors.

\begin{proposition}\label{contentformula}
Write $\Delta=4LN-M^2$ for the positive absolute discriminant of the primitive CM equation in Theorem~\ref{thm:raysdisc}. Let $c$ be the positive rational generator of the subgroup of $\mathbb Q$ generated by
$\ell(E),\ell(B_0),\ell(A)$. Then at the regular CM point
\[
 |\det T_{\rm CM}|=\frac{d^2D(p)}{D(b)c^2}\,\Delta .
\]
On a fixed rational ray the possible $c$ form a finite set determined by congruences on $(L,M,N)$. In particular the ratio of the two positive discriminants is a rational square.
\end{proposition}
\begin{proof}
Write $n(a+bz)=w_0+w_1 z+w_2 z^2$. By the pairing in the marked chart,
$(n(a+bz),n(a+bz'))=-D(b)(z-z')^2$. Hence in the $w$ basis the only nonzero Gram entries are the outer pair $-D(b)$ and the middle square $2D(b)$. The covector $(N,M,L)$ has inverse norm $(M^2-4LN)/(2D(b))$. Now $\ell/c$ is primitive integral in the ray lattice. Choose a basis of its kernel and complete by a vector on which $\ell/c$ is one. In this adapted basis the bottom right entry of the inverse Gram matrix equals the determinant of the kernel divided by the ambient determinant, by the cofactor formula. Substituting the norm and \eqref{eq:discray} proves the formula. The ratio $D(p)/D(b)$ is a square since $p$ is rationally proportional to $b$.

Finally clear the constant change-of-basis denominators by $s>0$. The three integral values $s\ell(E),s\ell(B_0),s\ell(A)$ are the product of a fixed nonsingular integral matrix $R$ and the primitive column $(N,M,L)^t$. Applying the adjugate shows that their gcd divides $|\det R|$. Thus $sc$ is obtained by taking the gcd with this fixed integer. It depends only on the column modulo $|\det R|$.
\end{proof}

\paragraph{Counting consequence.}
Consider a compact regular segment of a rational geodesic in the very same parameter $z$. On the finite congruence partition just constructed a determinant bound $Y$ for the surface becomes
$\Delta\le YD(b)c^2/(d^2D(p))$. Thus the primitive lattice count in the companion study on real CM arcs (XVI, Theorems B and the aggregate count) applies cell by cell. In a represented field the leading terms acquire the square root of that scale, while for unrestricted fields they acquire the whole scale. Each nonempty cell has the same hyperbolic density in its parameter. This counts marked inputs. A rational fractional-linear change in the modular argument must be made before primitivizing the CM equation.

\paragraph{A family of prescribed denominators.}
On $q_1=q_2=\exp(-2\pi i/d)$, $q_3=1$,
$q_v=\exp(2\pi i/d)\exp(2\pi i\sigma)$ with $d\ge3$ one has
$a=(0,-1,-1,0)/d$ and $b=p=(2,0,0,0)$. The integer $d$ is
exactly the minimal denominator of Theorem~\ref{thm:raysdisc}.
The determinant is $8d^2$ at non-CM, hence $200$ for fifth roots.
At $\sigma=i\sqrt N$ for integers $N\ge9$, the span
is generated over $\mathbb Q$ by $B_0$ and
$A+(4dN+2/d)E$. Clearing the reduced denominator
$k=d/\gcd(2,d)$ on this last vector gives the exact lattice
\[
 \langle8\rangle\oplus\langle8d^2k^2N\rangle .
\]
Indeed its two projected coefficients on $B_0,A$ must be integral
and only the second is restricted by the $E$ coordinate.
By \cite[Corollary~9.3]{II} these points carry convergent trinomial
formulas for $1/\pi$ with algebraic weights.
\subsection{Which Hilbert graphs meet this cusp?}
The integral marking connects the Hilbert coordinates of
Proposition~\ref{prop:hilbert-seven} directly with the mirror
coordinates. On type VII put $c=t_1=t_2$ and $d_0=t_0/2$.
The period in the $H\oplus\langle-4,8\rangle$ model is
$(1,-D(t),c,d_0)$ and the two upper half-plane variables are
\[
 \tau_1=c+\sqrt2d_0,\qquad \tau_2=-c+\sqrt2d_0.
\]
Here we choose the chamber with $t_3=0$, $t_1=t_2$ on the given
branches.

\begin{proposition}\label{prop:whichgraphs}
The Hilbert graphs of \eqref{eq:hilbert-graphs} supporting bounded
type VII rays in this chart are exactly the primitive classes
$h=(0,n,r,t')$, up to sign, satisfying
\[
 r>0,\qquad 0\le t'/r<1/2.
\]
For $t'=0$ require also $n/(4r)\notin\tfrac12\mathbb Z$. Their
affine equations are $n-4r t_1+4t't_0=0$. The five basic rows have
the following representatives.
\[
\begin{array}{c|rrrrr}
 &\mathrm{VII}\text{-}14a&\mathrm{VII}\text{-}14b&
 \mathrm{VII}\text{-}2a&\mathrm{VII}\text{-}2b&
 \mathrm{VII}\text{-}34\\ \hline
 n&-4&2&-1&-2&0\\
 r&3&3&1&3&6\\
 t'&1&1&0&0&1
\end{array}
\]
\end{proposition}
\begin{proof}
If $h=(m,n,r,t')$ is orthogonal to the period, the coefficient
of $\sigma^2$ along a ray is $-mD(b)$, so $m=0$. The negative
norm forces $r\ne0$. The linear term gives
$t'/r=m_1/(2m_v+2m_1)$ by the monomial description with
$m_1=m_2$. For zero slope $q_1$ is a constant phase, and the
exclusions $q_1\ne\pm1$ give the last restriction.

Conversely take $t_0=2r\sigma$,
$t_1=t_2=n/(4r)+2t'\sigma$, $t_3=0$. Then $t_v$ has slope
$r-2t'>0$ and rational constant part, so
\cite[Theorem~7.6]{II} produces the algebraic germ. It has type
VII by symmetry and uniqueness of the inverse. The table follows
from substitution. Inserting the same vectors in the determinant
formula of Proposition~\ref{prop:hilbert-seven} reproduces all
five absolute discriminants independently of the choice of basis
in \eqref{eq:discray}.
\end{proof}

For the denominator family the two variables are
$\sqrt2\sigma-1/d$ and $\sqrt2\sigma+1/d$. Thus the marked graph
is the translation $\tau_2=\tau_1+2/d$. The choices $d=4,6$
recover VII-2a and VII-2b up to the local change of Fourier parameter
in the table of Section~\ref{sec:setup}. The fifth roots correspond
to the translate by $2/5$. The formula for the norm takes the
primitive class $(0,-4,d,0)/\gcd(4,d)$. This describes an infinite
set of explicit graphs and the corresponding germs. It does not
identify their global rational parametrizations.

\subsection{A parity effect for the two signs of the base}
We specialize the marking to the three independent phases of
\cite[Theorem 9.4]{II}. Write $Q=\sum r_i^2$, and let $d$ be
the least common denominator of the three $r_i$. Put
\[
 m=\operatorname{lcm}\big(d,\operatorname{den}(4N+Q)\big),
 \qquad \lambda_e\in\{0,1\},\qquad
 \lambda_e\equiv m(\textstyle\sum r_i-e)\pmod2 .
\]
Here $\operatorname{den}$ is the positive reduced denominator.

\begin{corollary}\label{cor:signs}
For these CM fibres the integral transcendental lattice has matrix
and determinant
\[
 \begin{pmatrix}
 8&4\lambda_e\\
 4\lambda_e&2\lambda_e^2+8Nm^2
 \end{pmatrix},
 \qquad \det=64Nm^2 .
\]
When $m$ is odd the two signs give nonisometric integral lattices.
In particular the complex K3 surfaces are then nonisomorphic, although
the discriminants coincide. When $m$ is even this test gives the
same lattice for both signs.
\end{corollary}
\begin{proof}
The period has coordinates $t=(e+2i\sqrt N,-r_1,-r_2,-r_3)$.
Its rational plane, in the notation of Theorem~\ref{thm:marking},
is determined by
\[
 T_i=-r_i X\quad(i=1,2,3),\qquad
 W=2eT_0-(e^2+4N+Q)X .
\]
These equations follow by taking real and imaginary parts of the
quadratic coordinate. Integrality requires and suffices that
$X\in m\mathbb Z$ and $T_0$ be integral with
$T_0\equiv X\sum r_i\bmod2$. The form on this plane is
$2(T_0-eX)^2+8NX^2$. Taking $(X,T_0-eX)=(0,2),(m,\lambda_e)$
gives the displayed basis. Since $N\ge9$, the first basis vector
is the unique shortest vector up to sign. Its pairing ideal with
the entire lattice is $8\mathbb Z$ if $\lambda_e=0$ and $4\mathbb Z$
if $\lambda_e=1$. This invariant distinguishes the two matrices when
$m$ is odd. An isomorphism of the surfaces would induce an integral
isometry on the transcendental lattices.
\end{proof}

For instance $(1/7,1/5,1/3)$ with $N=19/2$ gives odd $m$
because $d$ and $\operatorname{den}(4N+Q)$ are odd. Even the
two equal phases $(1/5,1/5,0)$ at $N=9$ exhibit the effect:
$m=25$ and the matrices are $\operatorname{diag}(8,45000)$
and $\left(\begin{smallmatrix}8&4\\4&45002\end{smallmatrix}\right)$.
The proof is an application of the integral marking, independent
of decimal recognition of the two series.

The file \texttt{check\_parity.py} tests 100 pairs from the
three-phase catalogue using all maximal minors for saturation.
Exactly 60 pairs have distinct pairing ideals for the shortest
vector. The other 40 pairs have equal displayed Gram matrices.
This comparison is within each pair and gives no count of the
isomorphism classes across the catalogue.

\section{Uniformizing groups and dihedral covers}\label{sec:dihedral}

The inverse of a rational substitution in a modular identity can have
extra branching on the upper half-plane. We determine the inverse
parameters for all seven substitutions. We use $X=X_\ell(\tau)$ and
$G=G_\ell$ as in \emph{Seven Lines}, with $X=q+O(q^2)$ and
$q=\exp(2\pi i\tau)$. Write $\Gamma_\ell$ for the full Atkin--Lehner
extension $\Gamma_0(\ell)^+$ acting projectively. Here \emph{congruence}
means containing the image of a principal congruence subgroup, even
when the group itself contains nonintegral transformations.

\begin{theorem}\label{thm:sevenuniform}
For each of the seven rational maps $R$ the inverse branch $x$ of
$R(x)=X_\ell(\tau)$ is a Hauptmodul for a congruence subgroup of
$\Gamma_\ell$. The table gives its index $d$, cusp widths relative to
the unique base cusp, the numbers $n_2,n_4$ of elliptic points of orders
two and four, and all noncuspidal branch values on the $X$-line.
An entry $a^{[k]}$ denotes $k$ ramified points over $a$. Every listed
noncuspidal ramification index is two. There are no further elliptic
points. Here $u_\pm=(9\pm4\sqrt2)^{-1}$.
\begin{center}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Line&$d$&Widths&$(n_2,n_4)$&Noncuspidal branch values\\
\midrule
VIII-6 &2&2&$(4,0)$&$-1/4$\\
VII-14a&2&$1,1$&$(4,0)$&$u_+,u_-$\\
VII-14b&2&2&$(6,0)$&$\infty$\\
VII-2a&4&4&$(4,0)$&$1/256,\ \infty^{[2]}$\\
VII-2b&6&6&$(5,0)$&$(1/256)^{[2]},\ \infty^{[3]}$\\
VII-34&1&1&$(5,1)$&none\\
IX-6&6&$3,3$&$(6,0)$&$(1/32)^{[3]},\ \infty^{[3]}$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}[Proof of uniformization and signatures]
The base groups have one cusp at $X=0$, order two at the simple roots
of $G$ and orders $4,2,2,4$, respectively, at $X=\infty$ for
$\ell=2,6,14,34$. Indeed, set $E=\theta_q\log X$,
$\theta_q=q\,d/dq$. In Step~3 of the Schwarzian calculation of
\emph{Seven Lines}, the function
$(2E\theta_q^2E-3(\theta_q E)^2)/E^4$ has double poles at the
simple roots $a$ of $G$, with leading coefficient $-3a^2/4$,
and no other poles. At a finite nonzero value $a$ of elliptic order
$e$, substitution of $X-a\sim c(\tau-\tau_0)^e$ gives leading
coefficient $-(1-e^{-2})a^2$. Thus all finite elliptic values are
accounted for. By the hyperbolic area formula,
\[
 \sum(1-1/e)=1+\frac{[\mathrm{PSL}_2(\mathbb Z):\Gamma_0(\ell)]}
 {6\,[\Gamma_\ell:\Gamma_0(\ell)]}.
\]
The two indices here are respectively $(3,12,24,54)$ and $(2,4,4,4)$.
Subtracting $\deg G/2$ gives the claimed contribution at infinity.

The covering test is the local one underlying
Doran \cite{Dor},
Lemma~3.21, Theorem~3.22 and Remark~3.23. Away from cusps a local
degree $r$ over a point of order $e$ must divide $e$, with $e=1$
at ordinary points. Indeed the inverse branch pulled back to the
upper half-plane has local exponent $e/r$. When the divisibility
holds everywhere, normalizing the fibre product gives unramified
sheets over the simply connected upper half-plane. The inverse
branches are meromorphic there, and $\Gamma_\ell$ acts transitively
on them by connectedness of the punctured $x$-sphere. A branch
stabilizer consequently has index $\deg R$ and compactified quotient
the $x$-sphere, with order $e/r$ upstairs and cusp widths given by
the local degrees over zero. Conversely, failure of divisibility
precludes such a meromorphic inverse on the upper half-plane.

For VIII-6 the extra critical point is $-3$. For VII-14a the
discriminant in $x$ is $1-18X+49X^2$. For VII-14b the map is a
square. On VII-2a the finite critical point away from zeros and
poles is $-2$, and on VII-2b these points are $\pm1/2$.
For IX-6 the remaining critical points satisfy $x^3=1/8$.
Including zeros and poles, the ramification sums in the table
are $2d-2$ in every row. All local degrees pass the test.
The congruence assertion is proved below.
\end{proof}

\subsection{Four modular units and their towers}

Put $\eta_j=\eta(j\tau)$. The following data have
$r=q+O(q^2)$ and $1/X_\ell=r^{-1}+B+Cr$.
The column $b$ gives the common absolute value of the nonzero
eta exponents.
\begin{center}
\begin{tabular}{@{}clrrr@{}}
\toprule
$\ell$&$r$&$b$&$B$&$C$\\
\midrule
2&$w=(\eta_2/\eta_1)^{24}$&24&128&4096\\
6&$v=(\eta_3\eta_6/(\eta_1\eta_2))^4$&4&14&81\\
6&$t=(\eta_2\eta_6/(\eta_1\eta_3))^6$&6&16&64\\
14&$h=(\eta_2\eta_{14}/(\eta_1\eta_7))^3$&3&9&8\\
\bottomrule
\end{tabular}
\end{center}
The formulas for $w,v,h$ are the modular coordinates of
\emph{Seven Lines}. For the second level-six expression,
the eta quotient criterion and cusp order formula \cite[Theorems~1.64--1.65]{Ono} give orders
$(-1,1,-1,1)$ for $t$ and $(-1,-1,1,1)$ for $v$ at denominators
$1,2,3,6$ on $X_0(6)$. Both have trivial character. The difference
of the two expressions for $1/X_6$ has total pole degree at most
four, while multiplying either expression by $q$ gives
$1+10q+79q^2+352q^3+1431q^4+4160q^5+O(q^6)$ by finite products.
Thus the difference vanishes identically. All four units are
invariant under $\Gamma_0(\ell)$ by the eta quotient criterion.
The Fricke involution $W_\ell\tau=-1/(\ell\tau)$ sends $r$ to
$1/(Cr)$ by the transformation law of $\eta$.

\begin{proposition}\label{prop:dihedral}
For any row and $m\ge1$, choose $y=r^{1/m}$ positive on the
positive imaginary axis, and set
\[
 S=y^{-1}+C^{1/m}y,\qquad s=S/C^{1/(2m)}.
\]
Then $y$ and $s$ are Hauptmoduln of subgroups of indices $2m$
and $m$ in $\Gamma_\ell$, respectively. The first subgroup is
normal with dihedral quotient of order $2m$, and the second is
generated by it and $W_\ell$. The cusp widths are $(m,m)$ and
$(m)$, respectively. Both subgroups are congruence precisely
when $m\mid b$. The rational maps satisfy
\[
 X_\ell^{-1}=B+\sqrt C\,D_m(s),\qquad
 D_0=2,\quad D_1=s,\quad D_{j+1}=sD_j-D_{j-1}.
\]
\end{proposition}

\begin{proof}
The unit $r$ has neither zeros nor poles on the upper half-plane,
so the chosen root is holomorphic there. A translation by one
sends $y$ to $\exp(2\pi i/m)y$ by the expansion at infinity.
Fricke sends it to $C^{-1/m}/y$, with the constant fixed by
positivity. Every transformation in $\Gamma_\ell$ acts by one
of these rotations or a rotation followed by inversion, since
$r$ solves a quadratic equation over $\mathbb C(X_\ell)$.
Hence the indicated quotient acts faithfully, with order $2m$
(including the order-two case $m=1$). The rational map from $y$
to $X_\ell$ has degree $2m$ and the quotient by inversion has
coordinate $S$. This proves the index and Hauptmodul claims,
since all branches are meromorphic at cusps in a fractional
power of the local parameter. The two cusps $y=0,\infty$ are
exchanged by inversion. The recurrence follows by writing
$s=z+z^{-1}$ with $z=C^{1/(2m)}y$.

Here is the denominator argument for the precise congruence
cutoff. Compare Long and Kurth \cite{KL},
Corollary~10 and Lemma~11, for prime roots and bounded
denominators. When $m\mid b$, $y(m\tau)$ is a weight-zero eta
quotient with integral exponents at level $\ell m^2$. Its two
weighted exponent sums are $24$ and $-24$ respectively. The eta
quotient criterion gives a Dirichlet character, so the kernel
contains a principal congruence subgroup. Undoing the dilation
preserves this property by increasing the principal level by
a factor of $m$ if necessary.

Conversely write $q^{-1/m}y=U(q)^{b/m}$ with
$U(q)\in 1+q\mathbb Z[[q]]$ and $[q]U=1$, by the four products.
If $p$ divides the reduced denominator of $b/m$ to order $a>0$,
then
\[
 v_p([q^n]U^{b/m})=-an-v_p(n!) .
\]
Indeed the term $\binom{b/m}{n}(U-1)^n$ has this valuation at
degree $n$, while every earlier term has strictly greater
valuation. This contradicts bounded denominators for a congruence
modular function with algebraic expansion and poles only at cusps
(multiply by a sufficiently high power of $\Delta$ to obtain a
cusp form). Finally the $y$-stabilizer is the intersection of
the $s$-stabilizer and the $r$-stabilizer. The latter contains
$\Gamma_0(\ell)$, so the two cutoffs coincide.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:sevenuniform}]
The branches below use the same $\tau$ as $X_\ell(\tau)$.
Direct substitution verifies the formulas, with the notation
of Proposition~\ref{prop:dihedral}.
\[
\begin{array}{lll}
\text{VIII-6}&(v,2)&x=9/(S-3),\\
\text{VII-14a}&(h,1)&x=-h/(1+h),\\
\text{VII-2a}&(w,4)&x=8/(S-4),\\
\text{VII-2b}&(w,6)&x=1/S,\\
\text{VII-34}& &x=2X_{34}/(1-X_{34}),\\
\text{IX-6}&(t,3)&x=y .
\end{array}
\]
Thus these six groups are explicit and congruence. The dilation
$\tau\mapsto3\tau$ in the last formula gives
$x=(\eta_6\eta_{18}/(\eta_3\eta_9))^2$.

It remains to treat VII-14b, where $x=\sqrt{X_{14}}$. Let
$H$ be the stabilizer of $h$. Since $[\Gamma_{14}:H]=2$,
$H$ contains $\Gamma_0(14)$ with index two. In fact
$H=\langle\Gamma_0(14),W_7\rangle$ where we use the representative
\[
 A=\begin{pmatrix}7&-4\\14&-7\end{pmatrix}
\]
of $W_7$. It takes $\infty$ to $1/2$, a zero of $h$ by the eta
order formula, so it cannot take $h$ to $1/(8h)$. The matrices in
$H$ have representatives
\[
 g=\begin{pmatrix}7^\epsilon a&b'\\14c&7^\epsilon d'\end{pmatrix},
 \qquad\det g=7^\epsilon,\qquad \epsilon=0,1,
 \qquad a,b',c,d'\in\mathbb Z .
\]
The sign $\chi(g)=(-1)^{b'+c}$ is multiplicative since $a,d'$
are odd, and the possible scalar division by seven in products
does not affect parity.

On the genus-zero $h$-line the cusps are $0,\infty$, and the
order-two elliptic points are $-1,-1/8$ and $(-5\pm i\sqrt7)/16$,
as follows by pulling back through
$X_{14}=h/((1+h)(1+8h))$. At both cusps $\chi$ is negative on
primitive generators, the translation and its Fricke conjugate.
At the fixed point of $A$, $\tau=1/2+i\sqrt7/14$, $h$ is real
by its real Fourier expansion, and $\chi(A)=-1$. Conjugation
by $W_{14}$ exchanges the two real elliptic values and preserves
the sign, interchanging the off-diagonal parameters up to sign.

The matrix $A'=\left(\begin{smallmatrix}7&-2\\28&-7\end{smallmatrix}\right)$
in the same Atkin--Lehner coset has sign $+1$. Its fixed point
$\tau'=1/4+i\sqrt7/28$ has nonreal $h$. Otherwise $\tau'$ and
$-\overline{\tau'}$ are equivalent under $H$ because $h$ is its
Hauptmodul. Composing on the right with $A'$ if necessary gives
such an equivalence in $\Gamma_0(14)$. Equal imaginary parts
force $|14c\tau'+d'|=1$, hence $|c|\le2/\sqrt7<1$, leaving
only translations, which cannot identify them. Reflection in
the imaginary axis gives the conjugate elliptic point with
unchanged sign.

These six local signs agree with the monodromy of
$\sqrt{h/((1+h)(1+8h))}$, whose zeros and poles of odd order
are exactly the two cusps and the two real elliptic values.
Loops around the six points generate the punctured sphere's
fundamental group. Thus on $H$ the character is precisely $\chi$.
In particular the stabilizer of $x$ contains $\Gamma(28)$,
which proves the remaining congruence assertion.
\end{proof}

\subsection{A cubic pullback at level two}

Babei, Beneish, Roy, Swisher, Tobin and Tu \cite{Bab},
Theorem~1.1 and the table for $(2,4,\infty)$, give a general
modular construction with parameter $t_{2,4}=256X_2$.
In the present notation the tower $(w,3)$ gives
$1/X_2=64(s-1)^2(s+2)$. Taking $s=1+1/(4u)$ yields the
congruence coordinate $X_2=u^3/(1+12u)$. Put
\[
 A_j=\frac{(4j)!}{(j!)^4},\qquad
 H(u)=(1+12u)^{-1/2}Z_2\!\left(\frac{u^3}{1+12u}\right)
 =\sum_{n\ge0}h_n u^n .
\]
Here $Z_2(X)=\sum A_jX^j$. In particular
\[
 h_n=\sum_{0\le j\le n/3} A_j
 \binom{-j-1/2}{n-3j}12^{n-3j}\in\mathbb Z .
\]
Integrality follows by expanding $(1+12u)^{-1/2}$ using central
binomial coefficients and multiplying by $(1+12u)^{-j}$.

\begin{corollary}
The classical level-two $N=5$ evaluation of \cite{CCY} implies
\[
 \sum_{n\ge0}(30n+13)\frac{h_n}{24^n}=
 \frac{12\sqrt3}{\pi}.
\]
\end{corollary}
\begin{proof}
At $u=1/24$ the argument is $X=1/20736$. The logarithmic
derivatives with respect to $u$ of $X$ and of the prefactor
are $8/3$ and $-1/6$. Thus $(30u\,d/du+13)H$ equals
$80(2/3)^{1/2}(X\,d/dX+1/10)Z_2(X)$ there.
Use the classical identity
\[
 \sum_{j\ge0}(10j+1)A_j/20736^j=9/(2\sqrt2\,\pi).
\]
The series and its derivative converge absolutely because
$256|u|^3<1-12|u|$ on a disk slightly larger than $|u|\le1/24$.
\end{proof}

The example illustrates a general arithmetic property. Suppose
$a\in\mathbb Z$, $Q\in\mathbb Z[u]$, $Q(0)=1$ and
$d=\deg Q\le2$. If $1\le M\le4-d$, write
$Q^{-1/2}Z_2(au^M/Q)=\sum f_nu^n$. For every odd prime $p$,
the coefficients are $p$-integral and satisfy
\[
 f_{pn+i}\equiv f_n f_i\pmod p\qquad (0\le i<p).
\]
Indeed multinomial Lucas gives $A_{pn+i}\equiv A_n A_i$
and $A_i\equiv0$ for $(p-1)/4<i<p$. With $k=(p-1)/2$,
Frobenius gives the series quotient modulo $p$,
\[
 \frac{\sum f_nu^n}{\sum f_nu^{pn}}
 \equiv\sum_{0\le j\le k/2} A_j (a u^M)^j Q^{k-j}.
\]
Every summand has degree at most
$\max(dk,(M+d)k/2)\le p-1$, proving the claim by comparing
coefficients. This applies in particular to $h_n$, for which
the prime two also works since $H\equiv1\bmod2$.
The cubic evaluation is a transformed classical identity. No
priority claim, additional trinomial representation, or identification
of the derivative in $u$ with a transverse moment is assumed.
\section{Scope and further questions}
The marked graph calculation determines the quadratic space at a
type VII specialization. Global equations for the Hilbert modular
surface and the precise index of the geometric monodromy group
require additional arguments. The integral marking gives a direct
test of a proposed parametrization by its primitive lattice and
allows CM kernels to be computed without searching through all
lattices of a fixed discriminant. For the fifth roots one could
next seek explicit equations for the abelian surface and compare
the associated isogenies at the CM points.

\section*{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/III/}. The principal entry points are \path{Code/III/check_parity.py}, \path{Code/III/lattice_certificate.py}, \path{Code/III/rays.py}, \path{Code/III/uniformizers.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.
The versioned public equation catalogue, including proof locations and status, is available in the \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{Supercongruences Atlas (Seven Lines)}. The DOI archive supplies the remaining study-specific materials.

The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{Seven Lines grid in the Supercongruences Atlas} records numerical values on the original real branches. The point N16 on the second component lies outside that grid. The local checks are separate from the numerical catalogue.

The accompanying Python scripts use \texttt{sympy} 1.14.0 and
\texttt{mpmath} 1.3.0. Run \texttt{lattice\_certificate.py} to
verify the Smith forms and discriminant pairings,
\texttt{rays.py} for exact saturated kernels and Gram matrices,
and \texttt{uniformizers.py} for independent checks of the rational
maps, critical values and the level-two example. The numerical
checks are illustrative. The finite discriminant computation is
also specified in the proof of Theorem~\ref{thm:integral-trinomial}.

\section*{Preparation and review}
This research manuscript was assembled with assistance from OpenAI ChatGPT
and Codex for mathematical development, checking and exposition.
Parts of the manuscripts have been reviewed by the authors; further independent scrutiny is welcome.


\begin{thebibliography}{99}
\bibitem{SL} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, \emph{Seven lines of trinomial series for $1/\pi$ and their Ramanujan--Sato evaluations}, \href{https://hexagonmath.org/2612.09664v1}{HexagonMath 2612.09664v1} (2026).
\bibitem{II} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya, \emph{Trinomial K3 surfaces and mirror coordinates}, companion manuscript, 2026.
\bibitem{Nik} V.~V.~Nikulin, \emph{Integral symmetric bilinear forms and some of their applications}, Math. USSR Izv. \textbf{14} (1980), 103--167.
\bibitem{Mor} D.~R.~Morrison, \emph{On K3 surfaces with large Picard number}, Invent. Math. \textbf{75} (1984), 105--121.
\bibitem{SS} M.~Sch\"utt and T.~Shioda, \emph{Elliptic surfaces}, \href{https://arxiv.org/abs/0907.0298}{arXiv:0907.0298}.
\bibitem{CMS} A.~Clingher, A.~Malmendier and T.~Shaska, \emph{Six line configurations and string dualities}, \href{https://arxiv.org/abs/1806.07460v3}{arXiv:1806.07460v3}.
\bibitem{HLY} S.~Hosono, B.~H.~Lian and S.-T.~Yau, \emph{K3 surfaces from configurations of six lines in $\mathbb P^2$ and mirror symmetry II}, \href{https://arxiv.org/abs/1903.09373}{arXiv:1903.09373}, \href{https://doi.org/10.1093/imrn/rnz259}{doi:10.1093/imrn/rnz259}.
\bibitem{CCY} J.~M.~Campbell, S.~Cooper and D.~Ye, \emph{Quadratic irrational analogues of Ramanujan's series for $1/\pi$}, \href{https://arxiv.org/abs/2602.09352}{arXiv:2602.09352}.
\bibitem{Dor} C.~F.~Doran, \emph{Picard--Fuchs uniformization, modularity of the mirror map and mirror-moonshine}, \href{https://arxiv.org/abs/math/9812162}{arXiv:math/9812162}.
\bibitem{Ono} K.~Ono, \emph{The Web of Modularity}, CBMS Regional Conference Series in Mathematics \textbf{102}, AMS, 2004.
\bibitem{KL} L.~Long and C.~Kurth, \emph{On modular forms for some noncongruence subgroups of $\mathrm{SL}_2(\mathbb Z)$ II}, \href{https://arxiv.org/abs/0809.0020}{arXiv:0809.0020}.
\bibitem{Bab} A.~Babei, L.~Beneish, M.~Roy, H.~Swisher, B.~Tobin and F.-T.~Tu, \emph{Generalized Ramanujan--Sato series arising from modular forms}, \href{https://arxiv.org/abs/2202.13253}{arXiv:2202.13253}.
\end{thebibliography}
\end{document}